\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}

\usepackage[small,bf,hang]{caption}

\usepackage[ruled,linesnumbered]{algorithm2e}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{graphicx,subcaption,tikz}
\usepackage{comment,xspace,paralist}
\usepackage[shortlabels]{enumitem}
\setlist[itemize]{itemsep=2pt,parsep=0pt,topsep=4pt,partopsep=0pt}
\setlist[enumerate]{label=\upshape(\arabic*),itemsep=2pt,parsep=0pt,topsep=4pt,partopsep=0pt}
\usepackage{hyperref}
\usepackage{changepage}
\hypersetup{
    colorlinks=true,
    citecolor = blue,
    linkcolor=blue,
    filecolor=magenta,
    urlcolor=cyan,
}
\usepackage[margin=1in]{geometry}
\usepackage{verbatim}
\usepackage[capitalize]{cleveref}
\usepackage{color}
\usepackage{authblk}

\usetikzlibrary{decorations.pathreplacing, calligraphy}

\definecolor{ptInk}{HTML}{1D2A36}
\definecolor{ptTeal}{HTML}{14665F}
\definecolor{ptSlate}{HTML}{385B80}
\definecolor{ptRust}{HTML}{88451F}
\tikzset{
    pt diagram/.style={
        x=.07\linewidth, y=1cm, font=\small, text=ptInk,
        line cap=round, line join=round, inner sep=1.2pt
    },
    pt set/.style={draw=ptTeal, fill=ptTeal!5, line width=.62pt},
    pt dashed/.style={draw=ptSlate, dash pattern=on 3pt off 2pt, line width=.7pt},
    pt inner/.style={draw=ptTeal, fill=ptTeal!12, line width=.55pt},
    pt edge/.style={draw=ptInk, line width=.85pt},
    pt vertex/.style={circle, fill=ptInk, inner sep=0pt, minimum size=4.6pt},
    pt top/.style={draw=ptRust, line width=.58pt, rounded corners=1.8pt},
    pt bottom/.style={draw=ptSlate, line width=.58pt, rounded corners=1.8pt},
    pt block/.style={draw=ptInk, line width=.55pt, rounded corners=2.2pt}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\Crefname{claim}{Claim}{Claims}

\Crefname{subsection}{Subsection}{Subsections}

\Crefname{conjecture}{Conjecture}{Conjectures}
\theoremstyle{definition}

\expandafter\let\expandafter\oldproof\csname\string\proof\endcsname
\let\oldendproof\endproof
\renewenvironment{proof}[1][\proofname]{%
	\oldproof[\normalfont\bfseries #1]%
}{\oldendproof}

\usepackage{libertinus}
\usepackage{needspace}
\AddToHook{cmd/smallskip/before}{\ifvmode\Needspace{2.5\baselineskip}\fi}

\AtBeginDocument{%
  \setlength{\abovedisplayskip}{9pt plus 2pt minus 4pt}%
  \setlength{\belowdisplayskip}{9pt plus 2pt minus 4pt}%
}

\hypersetup{pdftitle={Polynomial chromatic bounds for graphs excluding an induced path},pdfsubject={A proof by sampling and projection}}
\newcommand{\cost}{c}

\title{Polynomial chromatic bounds for graphs wit an induced path}
\author[1]{Shenwei Huang}

    \author[2]{Yidong Zhou}

	\affil[1] {School of Mathematical Sciences and LPMC, Nankai University, Tianjin 300071, P.R.~China. Email: {\tt shenweihuang@nankai.edu.cn}.}

    \affil[2] {College of Computer Science, Nankai University, Tianjin 300350, China.}

\begin{document}
\maketitle

\begin{abstract}
In 1985, Gy\'arf\'as asked for improved bounds on the optimal $\chi$-binding function for $P_t$-free graphs.
Answering a question of Esperet, Lemoine, Maffray, and Morel, we prove that this function is polynomially bounded for every fixed $t$.
Our approach combines a projection lemma with a probabilistic method for constructing paths in which chords are allowed only between vertices in positions of the same parity.
A common sampling argument underlies both the construction of these paths and the passage from fractional to ordinary colorings with only a polynomial loss.
Our proof is self-contained and also yields an independent proof of the Erd\H{o}s--Hajnal property for paths.
\end{abstract}

\section{Statement and outline}
Graphs are finite and simple. Write $|G|$ for the number of vertices. Paths are induced and their order is their number of vertices. Write $\chi(X),\omega(X)$ for the chromatic and clique numbers on a vertex set $X$, with both zero on the empty set. An $\ell$-fold coloring assigns $\ell$ distinct colors to each vertex with disjoint assignments on edges. The minimum palette size is $\chi_\ell$. A fractional coloring assigns nonnegative weights to stable sets so that each vertex is covered to weight at least one. Its minimum total weight is $\chi_f$.
\begin{theorem}\label{main}
For every integer $t\ge2$ there is an integer $D_t$ such that every nonempty $P_t$-free graph $G$ satisfies $\chi(G)\le\omega(G)^{D_t}$.
\end{theorem}

The case of $P_7$ was studied in \cite{hz}. We give a separate proof of the path Erd\H os--Hajnal theorem in Section~\ref{ehsec}. We include \cite{ehr,eh} for historical context.

For $t\le4$ we have $\chi=\omega$. In fact a connected $P_4$-free graph on at least two vertices has disconnected complement. This holds for two vertices. For larger graphs remove a leaf $v$ of a spanning tree. The remaining graph is connected, so its complement has at least two components by induction. If the full complement were connected, $v$ would have a nonneighbor in each such component. Since $v$ has a neighbor, in one component there are a neighbor $x$ and a nonneighbor $y$ of $v$ nonadjacent to one another, using connectivity in the complement. For a nonneighbor $z$ of $v$ in another component, $v,x,z,y$ induce a path. This proves the assertion. Both parameters take maxima over components and add across complement components, proving equality by induction.

For the chromatic induction fix $t\ge5$ and assume $\chi\le\omega^p$ on nonempty $P_{t-1}$-free graphs for some positive integer $p$. Neither projection nor the separate proof of Theorem~\ref{pathEH} uses this assumption. All ambient graphs below are $P_t$-free unless specified otherwise. The auxiliary host in Section~\ref{sec:closed} is arbitrary. All probability spaces may be taken finite, with arbitrary real weights. Numerical parameters $W$ are integers.

Call a list of distinct vertices \emph{admissible} if positions of opposite parity are adjacent exactly when consecutive. Same-parity edges are unrestricted. For $1\le h\le t$ write $(A_h)$ for the following assertion.
\begin{quote}
There is a positive integer $E$ such that whenever $W\ge\max(2,\omega(G))$ and a random vertex set has each marginal at least $1/W$, if $\chi_f(G)>W^E$ then some fixed admissible list of length $h$ is entirely present with probability greater than $W^{-E}$.
\end{quote}
We prove three implications, all under the shorter-path assumption.
\begin{proposition}\label{all}
\leavevmode
\begin{enumerate}
\item If $(A_t)$ holds then $\chi_f(G)\le\omega(G)^a$ for all nonempty $G$, for some positive integer $a$.
\item For some positive integer $D'$, if $W\ge2$ and $\chi_f(G)\le W$ then $\chi(G)\le W^{D'}$.
\item For $1\le h<t$, $(A_h)$ implies $(A_{h+1})$.
\end{enumerate}
\end{proposition}
\begin{proof}[Proof of Theorem~\ref{main} from Proposition~\ref{all}]
For the induction step, $(A_1)$ holds with $E=2$ by considering one vertex. Iterate part 3 and apply part 1. If $\omega(G)\ge2$, part 2 with $W=\omega(G)^a$ finishes the proof. The edgeless case is immediate. The exponents depend only on $t$ and the bound already fixed at $t-1$.
\end{proof}

Part 1 uses two independent layers to eliminate same-parity edges. Parts 2 and 3 build rows of distributions. If the heads form a clique, each pair has a coordinate with very little mass that can be coupled on nonedges. Removing this mass lets us sample stable sets of rows.

\smallskip\noindent\textit{Conventions.}

Write $N[x]=N(x)\cup\{x\}$ for a closed neighborhood and $N(C)$ for the points outside $C$ with a neighbor in $C$, and $\mathrm{CN}(S)$ for the common neighbors of $S$ (the whole ambient set for $S=\varnothing$). A point sees its neighbors and misses its nonneighbors. It meets a set if it has a neighbor there and is complete to it if it sees every point in it. It is mixed on a set if it both sees and misses points of the set. Disjoint sets are anticomplete if no edge joins them. A subset $C$ of $W$ is $s$-closed in $W$ if there is no path of order $s$ starting in $W\setminus C$ with all later vertices in $C$.

Our main costs are $c=\chi$ and $c=\chi_f$. Both are monotone, subadditive, one on singletons, and take the maximum over components. For the last property, a fractional coloring of cost at most $b>0$ is equivalent to a law on stable sets with marginals at least $1/b$, by scaling and padding with the empty set. Sample independently on components.

For every nonempty $U$ there is a probability law $\mu$ on it with
\begin{equation}\label{dual222}
\chi_f(Z)\ge\chi_f(U)\mu(Z)\quad(Z\subseteq U).
\end{equation}
Indeed let $P$ be the convex hull of indicators of stable subsets of $U$. It is downward closed in the nonnegative orthant by thinning a random stable set. The largest $q$ with $q\mathbf1\in P$ is $1/\chi_f(U)$. For $\epsilon>0$ take a closest point $a\in P$ to $z=(q+\epsilon)\mathbf1$. Then $h=z-a$ is nonnegative and nonzero. Minimizing squared distance along segments gives $h\cdot v\le h\cdot a\le h\cdot z$ for all $v\in P$. Normalize $h$ to mass one and take a subsequential limit as $\epsilon\downarrow0$. The resulting law gives every stable set mass at most $q$. Summing against a fractional coloring of $Z$ gives \eqref{dual222}.

We also use a third cost in Section~2.
Write $\alpha(Z)$ for the stability number of the induced graph on $Z$. The \emph{Hall ratio} of $X$ is
\[
   c(X)=\max_{\varnothing\ne Z\subseteq X}\frac{|Z|}{\alpha(Z)},\qquad c(\varnothing)=0 .
\]
This cost is monotone, subadditive, and one on singletons. For subadditivity split $Z$ between the two sets and bound its stability number below by that of either part. The cost takes the maximum over components because stability numbers add across components.

On a board $X$ the first player before each move forbids a set of cost at most $m\ge1$, based on all prior moves. The second chooses a vertex of $X$ outside this set if possible. Each prohibition lasts one move. For a family $\mathcal F$ of subsets of $X$ let $\rho_m(\mathcal F)$ be the largest $k$ for which the second player can force the first $k$ choices to be distinct and to form a clique in a single member of $\mathcal F$. The member may depend on the play. Allow value zero and write $\rho_m(X)$ for the single-set version. One may take the union of the family as board. Restricting prohibitions shows monotonicity under containment of each member in a member of a larger family.

Ranks are nonincreasing in the budget. If all neighborhoods in $X$ have cost at most $u$, then
$c(X)\le1+(t-2)u$. Indeed, otherwise delete one point of a violating component, keeping a component of cost greater than $(t-2)u$ adjacent to that point. With a path of order $i$ whose last point alone meets a disjoint connected remainder of cost greater than $(t-1-i)u$, remove its neighbors in the remainder and keep a component of cost greater than $(t-2-i)u$. A removed neighbor touching this component extends the path. At order $t-1$ a final neighbor gives a contradiction.
Put $b_0=1$ and $b_j=2+(t-2)b_{j-1}$. Then $\rho_m(X)\le j$ implies $c(X)\le mb_j$. For $j=0$ this is immediate. For $j>0$ the vertices with neighborhood cost exceeding $mb_{j-1}$ together cost at most $m$, or the second player could start there and continue in the neighborhood by induction. Use the neighborhood bound on the remaining vertices. In particular $b_1=t$.

\section{Projection}
A contact graph on a family of sets joins distinct indices when their sets intersect or have an edge between them. For an ordered family of pairwise incomparable connected sets $M_i\subseteq W$, a \emph{witness from $j$ at $i$} is a point of $M_j\setminus M_i$ meeting $M_i$. One exists whenever $i,j$ are adjacent in the contact graph $J$, by connectivity and incomparability.

Also $J$ is $P_t$-free. For an induced path of order $t$ in $J$ take points in its end sets outside the neighboring sets. A shortest path between them in the union is induced. Label each point by any path index whose set contains it. The end labels are forced, and consecutive labels differ by at most one, so there are at least $t$ points.

\begin{lemma}\label{proj}
Let $X$ be $P_t$-free. Fix an integer $P\ge1$. Set $d_2=4t(P+1)$, $d_s=1000t d_{s-1}$ for $3\le s\le t$ and $C(t,P)=(t+4)d_t$. Let $R\ge2$, $m\ge1$, $Q\ge8+4R$ with $Q$ integral, and let $f:2^X\to[1,Q]$ be monotone. Suppose
\[
 \rho_m(X)\le R,\qquad c(X)>mQ^{C(t,P)} .
\]
There exist $Y,W\subseteq X$, an integer $2\le r\le4Q^{4/d_3}$, and sets $M_i\subseteq W$ as above with disjoint connected cores $H_i\subseteq Y\cap M_i$ such that $H_j\cap M_i=\varnothing$ for $i<j$. Their contact graph $J$ on the $M_i$ satisfies $\omega(J)<r$ and
\[
\begin{cases}
\chi_\ell(J)>\ell r^P\ \text{for some integer }\ell\ge m,& c=\chi,\\
\chi_f(J)>r^P,& c=\chi_f,\\
|J|>r^P,& c\text{ is the Hall ratio} .
\end{cases}
\]
At $i$ a legal request is any $S\subseteq W\cap N(M_i)$ of size at most $Q$. For every such request the response $H_i(S)=H_i\cap\mathrm{CN}(S)$ satisfies
\[
 c(H_i(S)\setminus Z)>m,\qquad f(H_i(S)\setminus Z)>f(Y)/r
\]
for every $Z\subseteq X$ with $c(Z)\le m$, including the empty set.
\end{lemma}

\begin{proof}
Suppose the conclusion fails. Keep $m$ fixed and suppress it in ranks. A path into $C$ starts outside $C$ and has every later vertex in $C$. Let $B_j(C)$ consist of the points in $N(C)$ starting no path of order $j$ into $C$. Closedness passes to components, is transitive at fixed order, and implies closedness at larger orders by truncation.

\smallskip\noindent\textit{The potential.}
For $\varnothing\ne Z\subseteq V\subseteq X$, a cover of depth $j$ in $V$ assigns to each $y\in Z$ a connected $R(y)\subseteq V$ into which $y$ starts a path of order $j$. Assigned sets must be nested or anticomplete. Let $q_j^V(Z)$ be the minimum of $\rho(Z)$ and the joint ranks of $\{Z\cap N(R(y)):y\in Z\}$ over such covers. Put
\[
  P_V(Z)=f(Z)\rho(Z)\prod_{j=2}^{t-1}q_j^V(Z).
\]
Restricting covers gives monotonicity in $Z$. Shrinking $V$ only increases the minimum. If $c(Z)>m$ every cover has positive rank since its external neighborhoods cover $Z$, so $1\le P_V(Z)\le Q^t$.

For $2\le s\le t$ put $\lambda_s=(100t)^{s-t-1}$. Consider any $D\ge d_s$ and $Y\subseteq V\subseteq X$ with $T=c(Y)$, $w=\rho(Y)$ and
\begin{equation}\label{eq:proj-ratio}
 T\ge mQ^{4D},\qquad
 \frac{c(Z)}{T}\le\left(\frac{P_V(Z)}{P_V(Y)}\right)^D
 \quad(Z\subseteq Y,\ c(Z)>m).
\end{equation}
The same inequality holds for each factor separately. Write $q_j=q_j^V(Y)$. Call $j$ active if $q_j\le w/4$, and for each active $j$ fix a minimizing cover with assignments $R_j(y)$. A set $A\subseteq Y$ is clean in $W\subseteq V$ if all these assignments for its points lie in $W$.

\smallskip\noindent\textit{Induction claim.}
For $A\subseteq Y\cap W$ clean in $W$ with $c(A)>4\lambda_s T$, there exist a connected $s$-closed set $C$ in $W$ and $H\subseteq A\cap C$ such that
\begin{equation}\label{claim}
 c(H)\ge c(A)-2\lambda_s T,\qquad
 c\left(H\cap\bigcup_{i=1}^u D_i\right)\le2\lambda_s T
\end{equation}
for any $u\le Q$ proper $s$-closed subsets $D_i$ of $C$.

For $s=2$ use a component of $W$ maximizing the cost of its intersection with $A$. A $2$-closed set is a union of components. Let $s\ge3$ and assume the claim at $s-1$ for all data. We use
\[
 t\,4^{-D/4}+t\,10^{-D}+2^{-D/4}<\lambda_3/(100t),\qquad
 (0.99)^D<0.9\lambda_3 ,
\]
which follow from $D\ge1000t^2$ and $\log_2(100t)\le2t$.

\smallskip\noindent\textit{Changing the ambient set.}

Suppose $U$ is $s$-closed in $W\subseteq V$ and $A\subseteq Y\cap U$ is clean in $W$. For each active $j$ put $E_j=\{y\in A:R_j(y)\not\subseteq U\}$. We prove
\begin{equation}\label{eq:proj-leaving}
 c(E_j)\le T(q_j/w)^{D/4}.
\end{equation}
We also need the following consequence. If $2\le r\le Q$ is real and $c(A)>Tr^{-D/2}$, some $Z\subseteq A$ has $c(Z)>Tr^{-3D/5}$ and satisfies \eqref{eq:proj-ratio} with ambient $U$, reference set $Z$ and exponent $d'=d_{s-1}$.

First prove the consequence assuming \eqref{eq:proj-leaving} only for $q_l<wr^{-4}$. These indices are active. Remove their $E_l$ from $A$. This costs at most $tTr^{-D}$, leaving a set $F$ of cost greater than $Tr^{-D/2}/2>m$. At the removed indices the covers restrict to $F$ inside $U$. At every other index $q_l^U(F)\le w\le r^4q_l$. Thus $P_U(F)\le r^{4t}P_V(Y)$.

Maximize $c(Z)/P_U(Z)^{d'}$ over $Z\subseteq F$ of cost greater than $m$, giving the local ratio bound. Write $\xi=c(Z)/T$. Since $P_U(Z)\ge P_V(Z)\ge P_V(Y)\xi^{1/D}$, maximality gives
\[
 \xi^{1-d'/D}\ge\frac{c(F)}{T}
        \left(\frac{P_V(Y)}{P_U(F)}\right)^{d'}
       > r^{-D/2-4td'-1}.
\]
Hence $\xi>r^{-3D/5}$ by $d'\le D/(1000t)$, and $c(Z)>mQ^{4D-3D/5}\ge mQ^{4d'}$.

If \eqref{eq:proj-leaving} fails, take a failing index $j$ with $q_j$ minimum and put $r=(w/q_j)^{1/2}\in[2,Q]$. Apply the consequence to $E_j$ in place of $A$. Indeed $c(E_j)>Tr^{-D/2}$ and $wr^{-4}=q_j^2/w<q_j$. Every needed exceptional set for $E_j$ is contained in the corresponding one for $A$, so minimality suffices. By the original rank ratio the resulting $Z$ satisfies
\[
 \rho(Z)>wr^{-3/5}=q_j r^{7/5}>2q_j.
\]
Apply the induction claim to the new pair inside $U$, starting with $Z$, clean for the new covers. This gives $H\subseteq Z\cap C$ of cost at least $(1-2\lambda_{s-1})c(Z)$ with $C$ $(s-1)$-closed in $U$.

Take a minimal \emph{original} assignment $L=R_j(y)$ among $y\in H$. Then $H\cap L=\varnothing$. Indeed if $z\in H\cap L$, its assignment meets $L$ by an edge from $z$ and excludes $z$, forcing a strictly smaller assignment. Since $y$ meets $L$ and $L$ leaves $U$, it contains a point $x\in N(C)$ by connectivity. We have $x\in W$ and $C$ is $s$-closed in $W$. Thus $C\setminus N(x)$ is proper and $(s-1)$-closed in $C$, by prefixing a violation with $x$. By \eqref{claim} the misses in $H$ cost at most $2\lambda_{s-1}c(Z)$. The neighbors in $H$ lie in $Y\cap N(L)$, of rank at most $q_j$. They cost at most $2^{-d'}c(Z)$ by the local rank ratio and $m\le 2^{-d'}c(Z)$. This contradicts the lower bound on $c(H)$, proving both assertions.

\smallskip\noindent\textit{Selecting a large piece.}

Start with $A_1=A$. While $c(A_i)>\lambda_s T$,
choose an inclusion-minimal connected $s$-closed set $U_i$ in $W$
with $c(A_i\cap U_i)>\lambda_s T$. Some component of $W$ qualifies.

By \eqref{eq:proj-leaving}
discard cost at most $t4^{-D/4}T$ from $A_i\cap U_i$ to make it
clean in $U_i$. More than $4\lambda_{s-1}T$ remains.
Apply the claim at $s-1$ inside $U_i$, keeping
$V,Y,D$. This gives $C_i$ connected and $(s-1)$-closed in $U_i$,
with $H_i\subseteq A_i\cap C_i$ clean in $U_i$ and
\[
 c(H_i)\ge c(A_i\cap U_i)-(2\lambda_{s-1}+t4^{-D/4})T.
\]

Thus $C_i$ is $s$-closed in $W$. Put $J_i=A_i\cap C_i$
and $A_{i+1}=A_i\setminus J_i$. This terminates since
$c(H_i)>0.97\lambda_s T$. Every component of a proper $s$-closed
subset of $C_i$ is $s$-closed in $W$ and properly contained in $U_i$.
By minimality and the maximum rule for components, every such
subset meets $J_i$ in cost at most $\lambda_s T$.

For $S\subseteq B_s(C_i)$ of size at most $Q$, the loss $c(H_i\setminus\mathrm{CN}(S))$ is at most $2\lambda_{s-1}T<\lambda_s T/20$. Indeed $C_i\setminus N(x)$ for $x\in S$ is proper and $(s-1)$-closed in $C_i$ by prefixing, so use the union bound in \eqref{claim} at $s-1$.

Fix $2\le j<s$. We claim
\[
 \rho\big(\{Y\cap B_{j+1}(C_i):i\}\big)<q_j/10 .
\]
Otherwise force a clique $K$ of $\lceil q_j/10\rceil$ vertices in $Y$
and then choose $i$ with $K\subseteq B_{j+1}(C_i)\subseteq B_s(C_i)$.
The number of moves is at most $w\le Q$. In $H_i\cap\mathrm{CN}(K)$
discard the points with active assignments leaving $C_i$, using
\eqref{eq:proj-leaving} in $W$. The remaining set $Z$ satisfies
\[
 c(Z)>(0.96\lambda_s-\lambda_s/20-t4^{-D/4})T
 >0.9\lambda_s T>(0.99)^D T>m.
\]
Hence $\rho(Z)>0.99w$ and $q_j^V(Z)>0.99q_j$.
If $q_j>w/4$, continuing in $Z$ forces more than $0.99w$ additional
vertices, impossible since $|K|>w/40$. Otherwise the original cover
at $j$ restricted to $Z$ has all assigned sets in $C_i$ and fixed
depth $j$. Its joint rank exceeds $0.99q_j$. Force another
$\lfloor0.99q_j\rfloor+1$ vertices in $Z$ in a common $N(R_j(y))$,
where $y\in Z$ is determined at the end. Every $x\in K$ is outside
$C_i$ and meets $R_j(y)$, since otherwise prefixing the witness from
$y$ by $x$ gives order $j+1$ into $C_i$. The combined clique
lies in $Y\cap N(R_j(y))$ and has order greater than $q_j$,
contradicting the original joint rank. All continuations work against
arbitrary new prohibitions because $Z$ is complete to $K$.

For $l<i$, a vertex $x\in C_l\setminus C_i$ meeting $C_i$ belongs to
$B_s(C_i)$. Its neighbors in $H_i$ cost more than $0.9\lambda_s T$
and have rank greater than $w/2$. They are outside $C_l$ by the
deletions and belong to $Y\cap B_s(C_l)$ by closedness, contradicting
the joint bound at $j=s-1$. Connectivity now gives $C_l\subsetneq C_i$
or anticompleteness, since $H_i$ is nonempty and avoids $C_l$.

Group points of $\bigcup_i J_i$ that meet some $C_l$ externally by the largest order $j$ of a path into any such set. Here $2\le j<s$. For a nonempty group $Z$, assigning a maximizing set to each point gives a cover of depth $j$. For each assigned $C_l$, every point of $Z\cap N(C_l)$ is in $B_{j+1}(C_l)$ by maximality of its own path order. Thus the joint bound gives $q_j^V(Z)<q_j/10$. By \eqref{eq:proj-ratio} or $m\le10^{-D}T$, the group costs at most $10^{-D}T$.

After these groups are removed the parts of the $J_i$ are pairwise anticomplete, since the later endpoint of any cross edge meets the earlier set externally. The final remainder costs at most $\lambda_s T$. Some $J_i$ therefore costs at least $c(A)-(\lambda_s+t10^{-D})T$. Take its $C=C_i$, $H=H_i$ and write $W_0=U_i$. The estimate on $H_i$ gives the first inequality of \eqref{claim}.

\smallskip\noindent\textit{Controlling a union.}
Let $D_1,\ldots,D_u$ be as in \eqref{claim}. Each is $s$-closed in $W_0$, meets $H$ in cost at most $\lambda_s T$ by minimality, and $H$ is clean in $W_0$. We bound the cost of $H\cap\bigcup_i D_i$ by removing parts at successive scales.

Fix a power of two $2\le r\le4Q^{4/D}$. Whenever the current remainder $B$ has $c(B\cap D_i)>Tr^{-D/2}$, apply the change of ambient set in $W_0$ to get $Z\subseteq B\cap D_i$ of cost $T'>Tr^{-3D/5}$ satisfying \eqref{eq:proj-ratio} in $D_i$ at exponent $d'$. Apply the induction claim inside $D_i$ starting with $Z$. We obtain a connected $(s-1)$-closed set $M_*$ in $D_i$ and $H'\subseteq M_*\cap Z$ of cost at least $(1-2\lambda_{s-1})T'$. Thus $M_*$ is $s$-closed in $W_0$. Take a component $H_*$ of $H'$ of the same cost. For any legal requests from $W_0\cap N(M_*)$, each missed set in $M_*$ is proper and $(s-1)$-closed by prefixing. Their union costs at most $2\lambda_{s-1}T'$ in $H_*$, so every response costs more than $0.9T'>2Tr^{-D}$.

Record this pair and delete $B\cap M_*$. Repeat at this scale until every remaining intersection costs at most $Tr^{-D/2}$. Keep just the inclusion-maximal containers $M_j$ and corresponding cores, in selection order. They cover the deletion, and later cores avoid earlier containers. For a nonempty deletion let $J$ be the contact graph. Since $r\le Q$, every response even after deleting cost $m$ costs more than $Tr^{-D}>m$, so has rank greater than $w/r$ and $f$-value greater than $f(Y)/r$ by \eqref{eq:proj-ratio}.

Put $q=\lfloor w/r\rfloor+1$. If $J$ had a clique on $\lfloor w/q\rfloor+1$ indices, process these
in reverse selection order. At $i$ request all previously chosen
vertices and one witness from each unprocessed set.
The previous choices avoid $M_i$ and were required to see a vertex
in it. The request size is at most $q\lfloor w/q\rfloor\le w\le Q$.
Force a clique of $q$ points in the response in the next $q$ moves
of the game on $Y$. These points are complete to all preceding ones.
This forces more than $w$ consecutive clique vertices, impossible.
Thus $\omega(J)\le\lfloor w/q\rfloor<r$.

Let $\ell$ be the largest cost of an intersection with a $D_i$ at the start of this scale. Then $\ell>Tr^{-D/2}>m$. Assign each deleted point to one retained container containing it. Each assigned part costs at most $\ell$ since its container lies in some $D_i$.

In the ordinary case $\ell$ is integral. Failure of the conclusion gives $\chi_\ell(J)\le\ell r^P$. Color each part in its index's palette. In the fractional case $\chi_f(J)\le r^P$. Sample a stable set of indices with marginals at least $r^{-P}$ and then a stable set in each selected part with marginals at least $1/\ell$. Since nonadjacent indices have anticomplete parts, both constructions give cost at most $\ell r^P$.

For the Hall ratio the failure of the conclusion gives $|J|\le r^P$, and subadditivity suffices.
At $r=2$ the graph $J$ is edgeless, so in every version the cost is at
most $\ell$. Empty deletions cost zero.

Starting with $H\cap\bigcup_i D_i$, use these steps on the successive
remainders at $r=2^j$ for $1\le j\le k=1+\lceil4\log_2 Q/D\rceil$.
Then $2^k\le4Q^{4/D}$. The first deletion costs at most
$\lambda_s T$. For $j\ge2$ the previous stopping rule
gives $\ell\le T2^{-(j-1)D/2}$ when needed. The remaining deletions
cost in total at most
\[
 T\sum_{j=2}^k 2^{-(j-1)D/2+jP}\le T2^{1+2P-D/2}.
\]
The final remainder costs at most $QT2^{-kD/2}\le T2^{-D/2}/Q$
by summing over the original sets. These two errors together are at
most $2^{-D/4}T$. This proves \eqref{claim} and completes the induction.

Finally put $V=X$ and maximize $c(Y)/P_V(Y)^{d_t}$ over subsets of cost greater than $m$. Since $P_V(V)\le Q^t$, $P_V(Y)\ge1$ and $c(V)>mQ^{(t+4)d_t}$, we have \eqref{eq:proj-ratio} at $D=d_t$. Apply \eqref{claim} with $s=t$, $W=V$, $A=Y$. Every subset of $C$ is $t$-closed in $C$, so deleting a point of $H$ leaves a proper closed subset meeting $H$ in cost at least $(1-2\lambda_t)T-1>2\lambda_tT$, a contradiction.
\end{proof}

\subsection{An independent proof of the path Erd\H os--Hajnal property}\label{ehsec}
\begin{theorem}\label{pathEH}
For every $t\ge2$ there is an integer $e_t\ge2$ such that every $P_t$-free graph $G$ satisfies
\[
                |G|\le\max\{\alpha(G),\omega(G)\}^{e_t}.
\]
\end{theorem}

We prove this by induction on $t$. The base through $t=4$ follows from $\chi=\omega$ and $|G|\le\alpha(G)\chi(G)$. Fix $t\ge5$ and use only the Hall ratio as cost in this proof. We give the argument in three steps. The first uses $e_{t-1}$. The next two alternate in a second induction on the length of a path entering a set. No chromatic induction hypothesis is needed.

\smallskip\noindent\textit{Two observations about Lemma~\ref{proj}.}
If $\alpha(H_i)> \alpha(Y)/r$ at each index, then $\alpha(J)<r$, since cores at stable indices are pairwise anticomplete. Also, order the indices by inclusion of closed neighborhoods in $J$, breaking ties by a fixed total order. Every chain is a clique. Longest chain lengths partition the indices into fewer than $r$ antichains, one of size greater than $r^{P-1}$.

Within this antichain, for adjacent $i,j$ take $k\in N_J[i]\setminus N_J[j]$. Request witnesses from $j$ and $k$ at $i$. Every responding point meets $M_j$ and lies outside $M_j$, since $M_k$ is anticomplete to $M_j$. Thus it can itself be requested at $j$. Call this a double request towards $j$.

\begin{lemma}\label{ehlist}
For some positive integer $l$, every $P_t$-free graph $X$ with $\alpha(X),\omega(X)\le u$, $u\ge2$ integral, and $|X|>u^l$ contains an admissible list of length $t$.
\end{lemma}
\begin{proof}
Project with $R=u$, $m=1$, $Q=8+4u$, $P=e_{t-1}+1$ and $f(B)=\max(1,\alpha(B))$. We may take $l=4C(t,P)+1$, since $Q\le u^4$, $\rho_1(X)\le u$ and $c(X)\ge|X|/u$. Thus $\alpha(J),\omega(J)<r$. The antichain above contains an induced $P_{t-1}$ by the induction hypothesis. Work along this path. At each position request the preceding chosen point if any, and make a double request towards the next position if any. Choose one responding point except at the last position, where we choose both ends of an edge in the response, possible since its cost exceeds one. Nonconsecutive containers on the path are anticomplete. The extra edge from position $t-2$ to $t$ is allowed since they have the same parity.
\end{proof}

For $2\le s<t$ consider the assertion $(B_s)$ below, with a positive integer exponent $a_s$ depending only on $t,s$. Let $L$ be a $P_t$-free spanning subgraph of an arbitrary graph $K$. Suppose that for each $x$ there is an $s$-closed set $D_x$ in $L$ satisfying
\[
             V(K)\setminus N_K[x]\subseteq D_x\subseteq V(L)\setminus\{x\}.
\]
Then
\[
           |L|\le\big(\alpha(L)\omega(K)\big)^{a_s}. \tag{$B_s$}
\]
For $s=2$ each component of $L$ is a clique in $K$, since $D_x$ is a union of components avoiding $x$. Thus $a_2=1$ works.

\begin{lemma}\label{ehmix}
Let $3\le s<t$ and assume $(B_{s-1})$. There is an integer $A\ge1$ with the following property. Take $m\ge1$, an integer $R\ge2$, and a $P_t$-free graph $X$ with $\rho_m(X)\le R$, $c(X)>mR^A$, and
\[
 \alpha(B)\ge\alpha(X)/R\quad\text{whenever }B\subseteq X,\ c(B)>m.
\]
For any random $s$-closed set $C$ in $X$, some $U\subseteq X$ has $c(U)>c(X)/R^A$ and $\Pr(0<|C\cap U|<|U|)\le1/R$.
\end{lemma}
\begin{proof}
Write $a=a_{s-1}$, $b=1+a(2+a(l+1))$, $P=b+1$. Put $Q=R^{4b+8}$ and $A=(4b+8)C(t,P)+1$. Then $Q\ge8+4R$, and every output $r$ of Lemma~\ref{proj} satisfies $3r^b\le3\cdot4^bQ^{4b/d_3}\le Q$, since $8b<d_3$.

Let $p(B)$ be $\Pr(0<|C\cap B|<|B|)$. In this event we say that $C$ mixes on $B$. Suppose the conclusion fails. Apply Lemma~\ref{proj} at budget $c(X)/R^A>m$ with the monotone function
\[
           f(B)=\max\{1,R^2\alpha(B)p(B)/\alpha(X)\}.
\]
The floor is inactive on $Y$ and all responses by the hypotheses and failure. Since each response $U$ lies in $Y$, the two factors separately give
$\alpha(U)>\alpha(Y)/r$ and $p(U)>p(Y)/r$. In particular $\alpha(J)<r$. Conditional on mixing on $Y$, each fixed response has mixing probability greater than $1/r$.

Take $r^b$ indices in the antichain and make double requests towards all neighbors among them. We use the following selection twice. Given $M$ indices with fixed legal requests, choose a single $C$ mixing on more than $M/r$ responses by averaging. At each such index choose a point of the response in $C$ and let $B_i$ be its component in $H_i\cap C$. Only one component per index is used.

Join these components when there is an edge between them. The resulting graph $L'$ is a spanning subgraph of the corresponding induced subgraph $K'$ of $J$. It is $P_t$-free by the shortest-path argument for contact graphs. For each $i$ take $x_i\in H_i\setminus C$ meeting $B_i$, possible by connectivity and mixing. Let $D_i$ consist of the components wholly missed by $x_i$. This excludes $B_i$ and contains every nonneighbor of $i$ in $K'$ other than itself. It is $(s-1)$-closed. Indeed, for a violating path of components take a shortest path from $x_i$ to the last one inside their union with $\{x_i\}$. The point $x_i$ meets the first component and misses all the others. Thus the path exists and has at least $s$ vertices by anticompleteness of nonconsecutive components. Its first $s$ vertices violate closedness of $C$.

By $(B_{s-1})$ we can therefore retain more than $(M/r)^{1/a}/r$ indices whose chosen points are stable, since $\omega(K')<r$. After the first selection, at each retained index request also the first chosen points at all its retained neighbors. The double requests ensure legality and at most $3r^b$ requests are used per index. Repeat the selection with these augmented requests, choosing $C$ afresh. The numbers retained after the first and second selections exceed $r^{1+a(l+1)}$ and $r^l$, respectively.

On these indices we have two stable sets of representatives. Across different indices a point of the first set and a point of the second are adjacent exactly when their indices are adjacent in $J$. Apply Lemma~\ref{ehlist} to the surviving induced subgraph of $J$ with $u=r$. Read the odd positions of its list in the first set and the even positions in the second. Distinct cores are disjoint, so this gives an induced $P_t$, a contradiction.
\end{proof}

\begin{lemma}\label{ehreturn}
Under the hypotheses on $s$ of Lemma~\ref{ehmix}, $(B_{s-1})$ implies $(B_s)$.
\end{lemma}
\begin{proof}
Let $A$ be as in Lemma~\ref{ehmix}. Put $R_0=2^{8A}$, take an integer $a\ge16$ large enough that $u^{H}>b_u$ for every $2\le u<R_0$, where $H=2aA$, and choose an integer $D>8AH+2$. We claim $c(L)\le(\alpha(L)\omega(K))^D$, which gives $(B_s)$ with $a_s=D+1$.

Suppose the claim fails. The hypotheses pass to induced restrictions by intersecting the $D_x$ with the retained set. Also we may remove $N_L(x)$ from $D_x$. A new violation would start at a removed neighbor. Prefix $x$ and take the first $s$ vertices to contradict the old closedness. Among nonempty induced restrictions choose one maximizing $c(L)/(\alpha(L)\omega(K))^D$, breaking ties by smallest order. Write
\[
 n=|L|,\quad \alpha_0=\alpha(L),\quad w=\omega(K),\quad
 T=c(L)>(\alpha_0w)^D .
\]
Then $w\ge2$ and $T=n/\alpha_0$ by taking a subset attaining the Hall ratio. For any nonempty $Z\subseteq V(L)$ put $v=c(Z)/T$. Maximality and monotonicity of both denominator factors imply
\begin{equation}\label{hallbounds}
 \alpha(L[Z])\ge\alpha_0 v^{1/D},\qquad
 \omega(K[Z])\ge w v^{1/D},\qquad
 |Z|\ge n v^{1+1/D}.
\end{equation}
For the last bound apply the first to a subset of $Z$ attaining $c(Z)$.

Set $m_R=T/R^H>w^{D-H}\ge w$ for integers $2\le R\le w$. We start with $\rho_{m_R}(L)\le R$ at $R=w$. Suppose this holds at $R\ge R_0$. Put
\[
       r=\lfloor R^{1/(8A)}\rfloor,\quad k=r+1,\quad S=R^a,\quad m=m_R.
\]
We prove $\rho_{m_r}(L)\le r$ by preventing $k$ consecutive clique choices from the start. All costs and ranks here are in $L$.

After any clique prefix, take as candidates its common neighbors. For each earlier choice $h_i$ we have recorded a set $U_i$ containing it, of cost greater than $2m$, with at most $n/S$ vertices $y$ for which $D_y$ mixes on $U_i$. Forbid all such vertices and remove them from the candidates. By \eqref{hallbounds} each of these forbidden sets costs at most $T S^{-1/2}$. Call a remaining candidate eligible if it belongs to a subset $U$ of the remaining candidates with cost greater than $2m$ and at most $n/S$ mixing vertices. The ineligible set $X$ costs at most $2mS^A$. Otherwise apply Lemma~\ref{ehmix} on $X$ at budget $m$ with rank bound $S$ and the law of $D_y\cap X$ for $y$ uniform in $V(L)$. Indeed $\rho_m(X)\le R$, and any subset of cost greater than $m$ has stability number at least $\alpha_0 R^{-H/D}\ge\alpha(X)/S$. Closedness passes to the restriction, so the resulting $U\subseteq X$ has cost greater than $2m$ and contradicts ineligibility.

Forbid $X$ as well. The total cost is at most
\[
         kT S^{-1/2}+2mS^A
          \le T(R^{1-a/2}+2R^{-aA})\le T R^{-a/4}\le m_r .
\]
If the next choice continues the clique, record a witnessing set for it. Otherwise the objective is already met.

If $k$ clique choices are made, for $i<j$ each $y\in U_j$ sees $h_i$ in $L$. Thus $h_i\notin D_y$ and, by the prohibition, $D_y$ avoids all of $U_i$. Hence every two distinct vertices in different sets are adjacent in $K$. Take cliques in $K$ from these sets in order, deleting vertices already used. Until we exceed $w$, this deletes cost at most $w\le m$ from the next set. Its remaining cost exceeds $m$, so by \eqref{hallbounds} it supplies a clique of size greater than $wR^{-H/D}$. Since $k>R^{1/(8A)}>R^{H/D}$, together they give more than $w$ vertices in a clique, impossible.

Iterate the descent until $2\le u<R_0$. The elementary rank bound gives $T\le b_um_u<T$, a contradiction.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{pathEH}]
This proves $(B_{t-1})$ starting from $(B_2)$. Put $K=L=G$ and $D_x=V(G)\setminus N_G[x]$. A violation of $(t-1)$-closedness can be prefixed by $x$ to give a $P_t$, since the first point of the violation sees a point in $D_x$ and therefore differs from $x$. Now $e_t=2a_{t-1}$ works.
\end{proof}

\section{Extraction and testing}
We now use $c=\chi$ or $c=\chi_f$, with the shorter-path chromatic hypothesis from Section~1. Put $\tau=1/e_t$ by Theorem~\ref{pathEH}. We use the same antichain partition and double requests as in Section~\ref{ehsec}. An antichain of cost greater than $r^{P-1}$ exists by subadditivity, since in the ordinary version $\ell\chi(J)\ge\chi_\ell(J)$.

A replacement of a path consists of disjoint nonempty sets in path order,
with consecutive sets complete to one another and nonconsecutive sets
anticomplete.

\begin{lemma}\label{exact}
There is an integer $A$ depending only on $t,p$ with the following property.
Let $X$ be a vertex set in a $P_t$-free graph, let $m\ge 1$, and suppose
$\rho_m(X)\le R$ for an integer $R\ge 2$. Given $n\ge 0$ vertices outside $X$,
put $B=(R(n+1))^A$. If $c(X)>mB$, there is in $X$ a replacement of
$P_{t-1}$ with every position of cost greater than $c(X)/B$.
All vertices of the replacement have the same neighborhood among the given
vertices.

\end{lemma}

\begin{proof}
Put $s=t-1$, $P=p+3$, $Q=t+8+4R+4n$, and take an integer $C$ at least the
exponent $C(t,P)$ in Lemma~\ref{proj}. We use the notation of that lemma.

First we obtain a set with constant test answers. This part is immediate for $n=0$. Suppose
$c(X)>mQ^{C+2}$ and put $u=c(X)/Q^{C+1}>Qm$. Suppose that every subset
of $X$ of cost greater than $u$ is mixed on at least one test,
meaning that the test vertex has both a neighbor and a nonneighbor in the
subset. Define $f$ to be the maximum of one and the number of mixed tests.
Apply Lemma~\ref{proj} at budget $u$, using $\rho_u(X)\le R$.
The number $a=f(Y)$ counts the mixed tests on $Y$ since each response has
cost greater than $u$.

Call a test available at $i$ if it is mixed on $H_i(S)$ for every legal
request set $S$ of size at most four. For each of these $a$ tests that is unavailable
at $i$ choose a witnessing request set, and take their union.
This is legal since $4n\le Q$. Every test mixed on the resulting response is
available at $i$, and there are more than $a/r$ such tests.

Work in each antichain above. For each test its available indices there induce a $P_s$-free graph. Indeed along such a path at each odd position make double requests towards the consecutive neighbors, then at each even position request the points chosen at the neighboring positions. Each position uses at most four requests. At each choice use mixedness to pick a point seeing the test at position one and missing it at all other positions. These points induce a path by the requests and anticompleteness, so prepending the test gives a $P_t$.

Use disjoint palettes across tests and antichains, coloring each test's available indices in each antichain with $r^p$ colors. In the fractional case give every class weight $r/a$. In the ordinary case each index gets at least $a_0=\lceil a/r\rceil$ colors, so repeat each color $\lceil\ell/a_0\rceil$ times, where $\ell\ge u>n\ge a_0$. The costs per antichain are at most $r^{p+1}$ and $ar^p\lceil\ell/a_0\rceil\le2\ell r^{p+1}$ respectively. Even summed over fewer than $r$ antichains these contradict Lemma~\ref{proj}.

Next let $V\subseteq X$, $h\ge m$, $c(V)>hQ^{C+1}$. Project $V$ with $f=1$ and budget $v=c(V)/Q^{C+1}$. The high-cost antichain contains an induced $P_s$ by the shorter-path assumption. Number its indices in path order. At $i<s$ make a double request towards $i+1$, with response $U_i$. Put $U_s=H_s$. All cost more than $v$. Each $x\in U_i$ for $i<s$ can be added to the requests at $i+1$, giving
\[
 c(U_{i+1}\cap N(x))>v .
\]
The witness from $i+1$ at $i$ is outside $M_i$, complete to $U_i$ and anticomplete to all earlier positions.

For $1\le j\le s$ put $\ell_1=C+1$, $\ell_{j+1}=\ell_j+C+2$ for $j<s$.
We claim that whenever $c(V)>hQ^{\ell_j}$, $V$ contains an exact replacement
of $P_j$ with each position of cost greater than $h$.
If $j<s$ we also require a point outside the replacement in $V$ complete
to its last position and anticomplete to the others. For $j=1$ take $U_1$
and its witness from the second position. Suppose the claim holds through $j<s$ and that
$c(V)>hQ^{\ell_{j+1}}$. Use the construction above, so $v>hQ^{\ell_j+1}$.

Process the pairs $i,i+1$ in order for $i=1,\ldots,j$. At step $i$ the
current set in position $i$ has cost greater than $v/Q$, and
position $i+1$ has not yet been restricted. Apply the claim for $i$ inside
the current set in position $i$, obtaining $i$ inner positions and the extra
point $y$. Each vertex $x\in U_{i+1}\cap N(y)$ must be complete to one of
these inner positions. Otherwise choose a nonneighbor of $x$ in each inner
position in order, then append $y,x$ and a neighbor at each successive
position $i+2,\ldots,s$, using the forward neighborhood bound.
This path is induced by the inner replacement, the conditions on $y,x$,
and anticompleteness between nonconsecutive outer positions.
Its order is $i+2+(s-i-1)=t$.

Consequently one inner position is complete to a subset of $U_{i+1}$
of cost greater than $v/i$. Keep this inner position in
position $i$ and the subset in position $i+1$. Earlier complete pairs are
preserved, and $i\le Q$ gives the bound for the next step.
After the last step, if $j+1<s$, the witness from $j+2$ at $j+1$ supplies
the extra point. This proves the claim.

Finally choose $A$ so that $B\ge Q^{C+2+\ell_s}$ for all $R\ge2,n\ge0$.
Apply the first part to $X$ and the claim for $s$ to the resulting set
with $h=c(X)/B$. All uses of the rank bound are valid by restriction
and by increasing the budget.
\end{proof}

\begin{lemma}\label{pack}
For some integer $A\ge1$ and all integers $R,j\ge2$, if $\rho_m(X)\le R$ and $c(X)>m(Rj)^A$, there are $j$ pairwise anticomplete subsets each of cost greater than $c(X)/(Rj)^A$.
\end{lemma}
\begin{proof}
Put $Q=8+4R+j$ and take an integer $P_0>1/\tau$. Set $m'=c(X)/Q^{C(t,P_0)+1}\ge m$ by taking $A$ large enough. For $B\subseteq X$ let $f(B)$ count the maximum number of pairwise anticomplete subsets in $B$ each of cost greater than $m'$, with a floor of one. Suppose $f(X)<j$. Apply Lemma~\ref{proj} at budget $m'$ with $P=P_0$. For a stable set of indices their cores are pairwise anticomplete and each costs more than $m'$. Thus the sum of their $f(H_i)$ is at most $f(Y)$, and each term exceeds $f(Y)/r$. So $\alpha(J)<r$. Since $\omega(J)<r$, the path Erd\H os--Hajnal property gives $|J|<r^{P_0}$, contradicting $\chi(J)>r^{P_0}$.
\end{proof}

\begin{lemma}\label{sample}
Fix an integer $b\ge5$. Let $R$ be a sufficiently large integer and suppose $\rho_m(X)\le R$. Let $\pi$ be the average of $N=R^b$ probability laws outside $X$ such that independent draws, one per law, form a stable set almost surely. Repetitions are allowed. There are $N$ tests, one from each support, and a set of cost at most $m$ in $X$ such that each $y\in X$ outside this set satisfies both statements, with $\delta=2R^4/N$.
\begin{enumerate}
\item If $y$ sees all tests then $\pi(V(G)\setminus N(y))\le\delta$.
\item The points $x\in X$ agreeing with $y$ on all tests but with $\pi(N(x)\triangle N(y))>\delta$ together cost at most $m$.
\end{enumerate}
\end{lemma}
\begin{proof}
On $n$ stable tests, a stable set in $X$ realizes at most $(n+1)^a$ neighborhood traces, where $a=\lfloor t/2\rfloor-1$. Indeed, shattering $a+1$ distinct tests gives representatives with traces
$\{1\},\{1,2\},\ldots,\{a,a+1\},\{a+1\}$
on them. Alternation gives a path of order $2a+3\ge t$. On any $a+1$ tests the indicator of a missing pattern vanishes, expressing the product of their bits as a combination of lower degree monomials. Thus indicators of individual traces are spanned by the monomials of degree at most $a$, proving the bound.

Suppose every first list of tests leaves violators of total cost greater than $m$. Choose two independent stable sets $S,T$ in $X$ using uniform colors in an optimal ordinary coloring or a normalized optimal fractional coloring, according to the cost. Either draw hits any set $U$ of cost greater than $m$ with probability at least $c(U)/c(X)>1/b_R$, since the colors meeting $U$ cover it and $c(X)\le mb_R$.

Sample the first list independently. With probability greater than $b_R^{-2}$ we find $y\in S$ and $x\in T\cup\{\top\}$ agreeing on that list but differing on $\pi$-mass greater than $\delta$, where $\top$ always answers yes. Indeed use the first list and $S$ alone to choose a violator $y$ if possible. At a chosen violator of (1) take $\top$, and otherwise use $T$ to hit its offending set in (2). Fix this pair before sampling an independent second list. With probability at least $1/2$ the pair differs on at least $R^4$ second tests, by variance at most the mean and mean greater than $2R^4$.

Alternatively fix $S,T$ and expose the two lists before independently swapping the two entries in each column by fair coins. Each original list is stable. There are at most $((N+1)^{2a}+1)^2$ pairs of answer vectors on all entries. For a fixed pair to agree throughout the first list but differ at least $R^4$ times on the second, at least $R^4$ orientations are forced. The probability is therefore at most
\[
 ((N+1)^{2a}+1)^2 2^{-R^4}<\tfrac12 b_R^{-2}
\]
by $\log b_R=O_t(R)$, a contradiction.
\end{proof}

\section{From lists to a fractional bound}\label{sec:closed}
We prove Proposition~\ref{all}(1). Use $c=\chi_f$ and the corresponding rank throughout this section.

Let $J^*$ be a stable expansion of a graph $J$, replacing every vertex by a nonempty stable set called a fiber, with all edges between fibers of adjacent vertices and no others.
We alternate two assertions, allowing arbitrary $J$ in the first.
\begin{itemize}
\item[$(F_s)$] Suppose $L$ is a $P_t$-free spanning subgraph of $J^*$. For each vertex $x$ there is an $s$-closed set $D_x$ in $L$ avoiding $x$ and containing all its nonneighbors in $J^*$ outside its fiber. Then $\chi_f(L)\le (2\omega(J))^a$ for a fixed positive integer $a$.
\item[$(C_s)$] There is an integer $A\ge1$ such that for all sufficiently large integers $R$ the following holds. Given a $P_t$-free board $X$, a probability law on $s$-closed sets $C_z$ of $X$, and $m\ge1$, if $\rho_m(X)\le R$ and $c(X)>mR^A$, some $U\subseteq X$ satisfies
\[
 c(U)>c(X)/R^A,\qquad
 \Pr(0<|U\cap C_z|<|U|)\le1/R .
\]
\end{itemize}

Call $z$ mixed on $U$ in the displayed event. Assertion $(F_2)$ holds. A $2$-closed set is a union of components. Thus in a component of $L$ any two vertices in different fibers must be adjacent in $J^*$. Color by fiber and reuse the palette between components.

\begin{lemma}\label{lift}
For $3\le s<t$, assuming $(A_t)$, $(F_{s-1})$ implies $(C_s)$.
\end{lemma}
\begin{proof}
Use the exponent $a$ of $(F_{s-1})$ and $E$ of $(A_t)$. Put
$b=2+4a$, $P=bE+1$, $Q=8+4R$.

Take $A$ sufficiently large that $R^A>2Q^{C(t,P)}$ for large $R$. Write $Z(B)$ for the event of mixedness on $B\subseteq X$. Put
\[
 m'=c(X)/R^A,\qquad f(B)=\max(1,R\Pr(Z(B))).
\]
We have $m'\ge m$, $\rho_{m'}(X)\le R$, and $c(X)>m'Q^{C(t,P)}$.
Assume the conclusion fails. Apply Lemma~\ref{proj} at budget $m'$ with the monotone function $f$. Since every response and $Y$ have cost greater than $m'$, their $f$ values exceed one. Consequently for $z$ drawn conditionally on $Z(Y)$,
\begin{equation}\label{mix222}
             \Pr\bigl(z\in Z(H_i(S))\mid Z(Y)\bigr)>1/r
\end{equation}
for every legal set of requests $S$.

Fix $z$. At each index $i$ with $z\in Z(H_i)$ take the components of $H_i\cap C_z$ as a fiber. Omit other indices and take the corresponding induced subgraph of the projection graph $J$ as base. On these components form $L$ by adjacency when there is an edge between them in $X$. They are pairwise disjoint and no two from one fiber are adjacent. Thus $L$ is a spanning subgraph of this stable expansion. It is $P_t$-free, since an induced $P_t$ of components would give a shortest path of order at least $t$ between the end components in their union.

For a component $B$ at index $i$ choose $a_B\in H_i\setminus C_z$ meeting $B$, possible by connectivity and mixedness. Let $D_B$ consist of the components missed entirely by $a_B$. This excludes $B$ and includes all its nonneighbors in the expansion outside its fiber. It is $(s-1)$-closed in $L$. Indeed, for a violating path $B_1,\ldots,B_{s-1}$ take a shortest path from $a_B$ to $B_{s-1}$ within the union of these components and $\{a_B\}$. It exists since $a_B$ meets $B_1$. It has at least $s$ vertices because $a_B$ misses $B_2,\ldots,B_{s-1}$ and nonconsecutive components are anticomplete. The first $s$ vertices contradict $s$-closedness of $C_z$.

By $(F_{s-1})$ fix a law on stable sets of $L$ selecting each component with probability at least $(2r)^{-a}$. This follows by normalizing a fractional coloring. Take the empty set if $L$ is empty. This law uses the original $H_i$ before requests. An outcome consists of $z$ as in \eqref{mix222} and this stable set. Let $B_i(S)$ be the event that $z$ is mixed on $H_i(S)$ and some point of $H_i(S)\cap C_z$ belongs to a selected component. This event decreases under further requests and
\[
                         \Pr(B_i(S))> r^{-1-2a}.
\]
At each $i$ minimize $\Pr(B_i(S))+|S|r^{-P}/(16t^2)$ over legal requests. By comparison with $\varnothing$ a minimizer $S_i$ has size at most $16t^2r^P$. Hence $4t$ further requests fit, since $r\le4Q^{4/d_3}$ and $4P/d_3<1$. By minimality such an addition decreases the probability by at most $r^{-P}/(4t)$.

Take two independent outcomes called layers. On the antichain of fractional cost greater than $r^{P-1}=r^{bE}$, keep the indices for which $B_i(S_i)$ holds in both layers. Their marginals exceed $r^{-b}$ by independence. Apply $(A_t)$ with $W=r^b$ to obtain a fixed admissible list of length $t$ for which all these events hold with probability greater than $r^{-P}$.

At every odd position make a double request towards each consecutive list neighbor in addition to $S_i$. In the first layer choose a certifying point from a selected component for this augmented event if possible. It is outside each neighboring container and meets it. In the second layer at each even position request in addition to $S_i$ the chosen points of its consecutive neighbors. Fix tie breaking and omit choices on failure. The extra batches are legal and have size at most $4t$. Since each second-layer batch depends only on the first layer, conditioning on that layer for the second-layer losses bounds the total unconditional probability of losing any required event by $t\cdot r^{-P}/(4t)$. Thus simultaneous success is possible. Within a layer the chosen points are pairwise nonadjacent by stability in the component graph. Consecutive positions are adjacent by request, and all other opposite-parity pairs are anticomplete by admissibility. The points lie in distinct cores and induce a $P_t$, a contradiction.
\end{proof}

Now consider the hypotheses of $(F_s)$ and let $w=\omega(J)$. We call $J^*$ the host. For an earlier point $x$ and a later row $U$, we use the following condition.
\begin{equation}\label{dich222}
 \text{$x$ misses all of $U$ in $L$, or $x$ sees $U$ outside its own fiber in the host.}
\end{equation}
We allow either alternative or both. The second means that each point of $U$ in a different fiber is adjacent to $x$ in the host.

\begin{lemma}\label{return}
For $3\le s<t$, $(C_s)$ implies $(F_s)$.
\end{lemma}
\begin{proof}
Put $d=t-2$, $b=t+10$. Take a common exponent $A$ for Lemmas~\ref{exact}, \ref{pack} and $(C_s)$ with error $R^{-2b}$, using parameter $R^{2b}$ for the last one. Choose
\[
 0<\theta<\tau^d/4,\quad F=(b+1)A+6,\qquad B=(b+5)A .
\]
Take $R_0$ sufficiently large in terms of these constants. Choose integers
\[
 H>4(F+B+10),\quad u^H>b_u\quad(2\le u<R_0),\qquad D>H/\theta+H+10 .
\]

We prove $c(L)\le w^D$ for nonempty instances, using $c(L)$ to mean $c(V(L))$. Suppose otherwise and choose an instance with minimum $w$. Then $w\ge2$. The hypotheses are hereditary, intersecting each $D_x$ with the retained board and omitting empty fibers. In particular for $T=c(L)>w^D$ and $2\le R\le w$, put
\[
              m_R=T/R^H,\qquad q=\lceil w/R^\theta\rceil .
\]
Every set of fractional cost greater than $m_R$ contains a host $q$-clique. Otherwise the restricted host clique number is less than $w/R^\theta$ and minimality gives cost at most $(w/R^\theta)^D<m_R$. Also $m_R>w^{D-H}\ge w$.

Suppose $\rho_{m_R}(L)\le R$, starting at $R=w$. For $R\ge R_0$ put $r=\lfloor\sqrt R\rfloor$, $k=r+1$, $m=m_R$ and $z=mR^F$. We will prevent $k$ consecutive clique choices from the start at budget $m_r$.

\smallskip\noindent\textit{Recording rows.}
Replace $D_x$ by $D_x\setminus N_L(x)$. This preserves the required host nonneighbors and closedness. Any new violating path would start at a removed neighbor of $x$. Prefixing $x$ and taking the first $s$ vertices contradicts the old closedness.

Each chosen head and $d$ further sets called slots will form a replacement of $P_{t-1}$ in $L$, with the head alone in its position. This is one row. Trim each slot to cost in $(z,z+1]$ by adding vertices one at a time. In it pack $N=R^b$ anticomplete pieces by Lemma~\ref{pack}, each costing more than
\[
             z/(RN)^A > 2mR^4.
\]
Take the equal mixture of their dual laws \eqref{dual222} as the slot law. Apply Lemma~\ref{sample}(1) on the complement of this slot in $L$, with these $N$ laws. Record the tests and the exceptional set of cost at most $m$. All later rows may depend on these tests, as the guarantee is simultaneous on the whole complement.

Before each move remove all earlier rows and their exceptional sets. Let $\sigma$ be the average of the earlier slot laws. A point is eligible if it belongs to the first position of a replacement of $P_{t-1}$ in the remainder, with all costs greater than $z$ and identical answers throughout to all earlier tests. Require also that all earlier slot points outside a set of $\sigma$-mass at most $R^{-2b}$ satisfy \eqref{dich222} against the whole replacement. Ignore the earlier-row conditions on the first move.

The ineligible points cost at most $zR^B$. Otherwise apply $(C_s)$ there with the law of the restricted $D_x$ for $x$ drawn from $\sigma$. For the resulting set all but the exceptional $x$ either miss it in $L$ or see it in the host outside their fiber, according as $D_x$ contains or avoids it. With no previous slots keep the full ineligible set. Lemma~\ref{exact} with at most $dkN$ tests gives an eligible point since $R^A(R(dkN+1))^A\le R^B$. Thus we may forbid all exclusions and ineligible points at cost
\[
 k(1+d(z+1+m))+zR^B\le mR^{H/2}\le m_r .
\]
For each legal head take such a replacement, reduce the first position to the head and record the row. Ineligibility forbids only the choice of a head.

\smallskip\noindent\textit{Sampling the array.}
Suppose the heads form a clique. Each later head sees some entire slot of each earlier row, or it precedes the earlier head and one missed point per slot on an induced $P_t$. Assign one such column to the pair.

Independently sample one representative per slot from its law. Call a point good if it satisfies \eqref{dich222} against every later row. In any slot the bad mass is at most $dk^2R^{-2b}$ by converting from the mixture of at most $dk$ laws at each later step. For each assigned pair, condition on the later representative in its column. It avoids the earlier exception and agrees with its head on the earlier tests. By Lemma~\ref{sample}(1) the chance that the earlier representative misses it is at most $2R^4/N$. Hence with failure probability at most
$d^2k^3R^{-2b}+2k^2R^4/N=o(1)$ all representatives are good and every assigned edge occurs in its column.

Fix $\ell=\lceil2R^\theta\rceil$ rows in one column. Expose their representatives backwards. Just before revealing row $i$, let $U_i$ consist of the good points in its slot seeing all already revealed representatives of these rows. If its slot mass exceeds $R^{-4}$ then $c(U_i)>2m$, by \eqref{dual222} in a piece with dual mass above $R^{-4}$. There are at most $w/q\le R^\theta$ such large sets. Indeed each point in $U_i$ sees every later row among these $\ell$ in the host outside its fiber by \eqref{dich222}. Thus in forward order we can concatenate host $q$-cliques in the large sets. Before exceeding $w$ we need delete only the at most $w\le m$ previously used fibers, stable in $L$, leaving cost greater than $m$.

For a clique of good representatives, at least $\ell/2$ draws must therefore hit $U_i$ of conditional mass at most $R^{-4}$. For any specified $j$ draws this event costs at most $R^{-4j}$ in probability by successive conditioning. Over all choices of columns, rows and specified draws the probability is at most $d(2kR^{-2})^\ell=o(1)$.

Fix a successful array with no such clique. Apply path Erd\H os--Hajnal successively to the $d$ columns of representatives in $L$. The guaranteed size at each step is at least $k^{\tau^d}>\ell$, so we can retain two rows nonadjacent in every column, contradicting their assigned edge.

This proves $\rho_{m_r}(L)\le r$. Iterate down to $2\le u<R_0$. By the elementary rank bound $T\le b_um_u<T$, proving $(F_s)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{all}(1)]
Starting with $(F_2)$, alternate Lemmas~\ref{lift} and~\ref{return} up to $(F_{t-1})$. Take $J=L=G$ with singleton fibers and $D_x=V(G)\setminus N_G[x]$. Prefixing a violation of $(t-1)$-closedness by $x$ gives a $P_t$ (the first vertex of the violation sees $D_x$ and hence differs from $x$). Thus $\chi_f(G)\le(2\omega(G))^a$, which suffices by doubling $a$ when $\omega(G)\ge2$. Edgeless graphs are immediate.

\end{proof}

\section{A common setup for rounding and extension}\label{sec:setup}
Assume $\omega(G)\le W$ with $W\ge2$. A random vertex set has presence events $A_x$ of probability at least $1/W$. We bound $c(G)$ by a power of $W$ in two settings.
\begin{itemize}
\item For Proposition~\ref{all}(2) use $c=\chi$, $E=1$ and the random stable set given by $\chi_f(G)\le W$.
\item For part 3 use $c=\chi_f$ and $(A_h)$ with exponent $E$. Suppose each fixed admissible list of length $h+1$ is present with probability at most $W^{-e_0}$, with $e_0$ chosen below.
\end{itemize}
Fix a common exponent $A$ for Lemmas~\ref{exact} and~\ref{pack}, then enlarge $p$ to $\max(p,A)$ without changing $A$. In part 3 every set of fractional cost greater than $W^p$ contains an admissible list of length $h+1$. Indeed Lemma~\ref{exact} with $m=1$, $R=W$ and no tests gives a replacement of $P_{t-1}$ with an edge in the last position. Taking one vertex per earlier position and both ends of this edge in order gives an admissible list of length $t$.

\smallskip\noindent\textit{Parameters.} Choose integers

\[
 C_0=10^4(t+1)^2(E+1),\quad
 V=10^4C_0(A+1),\quad U=10V,\quad P=U+10E+10 .
\]
At scale $R$ we will use $Q=R^U$ in the fractional projection lemma, so its output parameter is at most $4Q^{4/d_3}\le R^2$ for large $R$. Write
\[
 F=3V+U C(t,P)+10,\qquad d=t-2,\qquad
 \gamma=1/(20d),\quad \eta=\gamma/(10^5C_0).
\]

Take an integer $K>10000C_0+(2p+10)/\eta$ and put $e_0=(t+3)K+p+100$.

Choose a sufficiently large integer $R_0\ge16$ depending on the constants so far, then integers
\[
 H>10^6(F+V+1)(A+1),\quad u^H>b_u\ (2\le u<R_0),\quad
 D>100H(K+p+10)/\gamma .
\]
The required lower bounds on $R_0$ are uniform in these $H,D$. Suppose $c(G)>W^{(p+9)D}$.

Subdivide atoms of the outcome space $(\Omega,\nu)$ to have mass at most $\delta_0=W^{-10(p+10)}$, preserving all joint probabilities. An instance consists of $\varnothing\ne Y\subseteq V(G)$, $\delta_0\le b\le1/W$, and events $B_x\subseteq A_x$ for $x\in Y$ with $b\le\nu(B_x)\le2b$. To reach a threshold $b'\ge\delta_0$, add atoms until first reaching it, obtaining mass at most $2b'$. Call $x$ active on $B_x$. Put $\Omega_0=\bigcup_{x\in Y}B_x$, $M=\nu(\Omega_0)$ and $\nu_0=\nu(\,\cdot\mid\Omega_0)$.

\smallskip\noindent\textit{Scoring a random map.}
On a support $U\subseteq Y$, which may include unused vertices, consider a random map $\phi:\Omega\to U\cup\{\bot\}$. Each realization has stable image after omitting $\bot$ and can return $x$ at $z$ only if $z\in B_x$. The entire map is sampled independently of the queried outcome. Denote by $\pi_z$ its output law on $U$, a subprobability which omits $\bot$. For any subprobability $\theta$ put
\[
 w(\theta)=\max_{S\ {\rm stable}}\theta(S),\qquad
 L(\theta)=\|\theta\|^2/w(\theta),\qquad L(0)=0,
\]
where $\|\theta\|$ is total mass. For a partition $\mathcal P$ of $U$, possibly one block, score the map by
$\int\sum_{C\in\mathcal P} L(\pi_z|_C)\,d\nu(z)$.
For positive integers $n\le W^K$ let $h_n$ be the maximum score over maps and partitions with $|U|\le n$, and set $h_*=\min_n(W^K/n)^\eta h_n$. Maxima exist by finiteness of supports and partitions, compactness of the simplex of map laws and continuity at zero from $L(\theta)\le |U|\|\theta\|$. Restricting vertices and events cannot increase them.

We have $b\le h_n\le W^{p+2}$. One vertex gives the lower bound. The integrand is at most the fractional cost $a$ of the active vertices in $U$, since $\|\theta\|\le a w(\theta)$ on each block and block masses sum to at most one. In the ordinary case $a\le1$. In the fractional case $a\le W^p$ unless an active list of length $h+1$ occurs on the fixed support, of probability at most $W^{tK-e_0}$ by a union bound. On this exception use $a\le W^K$.

\smallskip\noindent\textit{Extremal choice.} Choose an instance maximizing $T(b^4/(M h_*))^D$, where $T=c(Y)$. The finite choices of events and closed intervals of possible $b$ give a maximum. Comparing with the whole graph at $b=1/W$ gives
\[
 T b^{2D}\ge T(b^4/(M h_*))^D\ge c(G) W^{-(p+6)D}.
\]
Since $T\le c(G)$, we have $b\ge W^{-(p+6)/2}$ and $T>W^{3D}$. On a nonempty $X\subseteq Y$ with further restricted events and parameter $b'$, use primes for the new quantities. Then
\begin{equation}\label{ext}
       c(X)/T\le\left((b/b')^4(M'/M)(h_*'/h_*)\right)^D.
\end{equation}
In particular, if all new events are confined to a region of measure $u$, then $M^\prime\le u$ and $h_*^\prime\le h_*$.

Let $n_*$ attain the minimum defining $h_*$ and put $v=h_{n_*}$. Since $(W^K/n_*)^\eta b\le W^{p+2}$ we have $n_*\ge W^{10000C_0}$. Every restriction satisfies
\begin{equation}\label{inherit}
              h'_n\ge(n/n_*)^\eta (v/h_*)h_*'\qquad(1\le n\le n_*).
\end{equation}

\section{Building and testing the maps}\label{sec:map}
At integer scales $2\le R\le W$ put $m_R=T/R^H$. Start with $R=W$, where $\rho_{m_W}(Y)\le W$, and replace each $R\ge R_0$ by $r=\lfloor\sqrt R\rfloor$. Work at $R\ge R_0$ assuming the rank bound at this and all previous scales. We shall prove $\rho_{m_r}(Y)\le r$. Terminating at $2\le u<R_0$, or starting there, then gives $T\le b_um_u<T$.

Put
\[
 N=R^{3000C_0},\quad n=\lfloor n_*/R^{4000C_0}\rfloor,\quad P_R=(R^2N)^A,
 \qquad q=(v/M)R^{-\gamma}.
\]
Given allowed events $E_x\subseteq B_x$, a \emph{system} is a random map as in Section~\ref{sec:setup}, returning $x$ only on $E_x$. Its domain in the deterministic case is $\{z:\phi(z)\ne\bot\}$. We use two forms. Write $\alpha_z$ for its output law, omitting $\bot$.
\begin{itemize}
\item In the ordinary setting it is a deterministic map with support its image excluding $\bot$, of size at most $Rn$. Its domain has measure at least $MR^{-\gamma}$.
\item In the fractional setting choose uniformly, for the whole map, one of $N$ random maps on pairwise anticomplete supports, called parts. Each part has support of size at most $Rn$ and its output law $\pi_z$ satisfies
\begin{equation}\label{presence}
 \int\|\pi_z\|\,d\nu_0\ge R^{-\gamma},\qquad w(\pi_z)\le1/q\quad\text{for all }z .
\end{equation}
Thus the average $\alpha_z$ satisfies \eqref{presence} too. The system support is the union of the part supports.
\end{itemize}

\begin{lemma}\label{parts}
If $X\subseteq Y$ has cost greater than $m_R P_R$ and $\nu(E_x)\ge b/4$ on $X$, there is a system in $X$ using the allowed events.
\end{lemma}
\begin{proof}
It suffices to construct the fractional-setting maps with \eqref{presence} in either setting. In the ordinary case take one realization of one part with at least the average domain measure. By Lemma~\ref{pack} pack $NR$ pairwise anticomplete pieces of cost greater than $m_R$ and assign $R$ to each part. For one part start with the empty map, whose only output is $\bot$. Process the pieces successively, adding a map on at most $n$ new vertices at each step. Always keep the first nonempty output and take the union of the supports. The combined image is stable by anticompleteness.

Stop when the first bound in \eqref{presence} holds. Otherwise the region $D'$ where the current probability of a nonempty output is at least $1/2$ has measure at most $2MR^{-\gamma}$. In the next piece discard points with $\nu(E_x\cap D')\ge b/8$. By \eqref{ext} with events there at threshold $b'=b/8$, their cost is at most $T(2\cdot8^4 R^{-\gamma})^D<m_R/2$. On the rest use events inside $E_x\setminus D'$ at threshold $b/8$. By \eqref{ext} and \eqref{inherit},
\[
 h'_n\ge v(n/n_*)^\eta(2R^H)^{-1/D}/8^4>vR^{-\gamma/8},
\]
since $n/n_*\ge R^{-4001C_0}$ and $4001C_0\eta+H/D<\gamma/10$.

Choose a maximizing map and partition there. At each $z$ suppress outputs in blocks whose measure $\theta$ has $w(\theta)>\|\theta\|/q$. Such blocks contribute at most $q\|\theta\|$ each, so the score lost is at most $Mq$. Draw this new map independently. Keep all blocks separate. Each retained new block measure is multiplied by the probability that the old map has no output, at least $1/2$ wherever that block is used. The old block measures are unchanged. Hence the score increases by at least
\[
          (vR^{-\gamma/8}-Mq)/2>v/R .
\]
Every retained block measure satisfies $w(\theta)\le\|\theta\|/q$ even after scaling. Summing over blocks, the second bound in \eqref{presence} holds throughout. Since the combined support has at most $Rn\le n_*$ points, its score is at most $v$. We cannot exhaust all $R$ pieces.
\end{proof}

\smallskip\noindent\textit{A fixed stable image.}
Fix a map $\phi:\Omega\to U\cup\{\bot\}$ with $U\subseteq Y$ and stable image after omitting $\bot$. It may return only active points. Write $\pi_\phi$ for the subprobability of its nonempty outputs under $\nu_0$. For $y\in Y\setminus U$ put $I_y=U\setminus N(y)$.

\begin{lemma}\label{test}
The points $y$ satisfying both conditions below together cost at most $m_R$.
\[
  \pi_\phi(I_y)\le R^{-1024C_0},\qquad
  \nu\{z\in B_y:\phi(z)\in I_y\}\ge bR^{-20C_0}.
\]
\end{lemma}
\begin{proof}

Suppose otherwise. Set $\beta=1/32$. Keeping $U$ fixed, take the largest integer $L\ge R^{1024C_0}$ for which some such map $\phi$ and $X\subseteq Y\setminus U$ of cost greater than $T/L^H$ satisfy, for all $y\in X$,
\[
 \pi_\phi(I_y)\le L^{-1},\qquad \nu(F_y)>bL^{-\beta},
 \qquad F_y=\{z\in B_y:\phi(z)\in I_y\}.
\]
The initial scale works, and $bL^{-\beta}<M/L\le1/L$ gives $L\le W^{p+7}$.

Put $m'=T/L^{2H}$. Then $\rho_{m'}(Y)\le L^4$. Indeed if $L^2\le W$, the smallest previous scale $S\ge L^2$ has successor below the integer $L^2$, so $S<L^4$ and $m_S\le m'$. Otherwise use $\omega(G)\le W<L^2$. We have $m'\ge1$ by $D>2H(p+7)$.

Use Lemma~\ref{sample}(2) on $X$ at budget $m'$, rank bound $L^4$ and exponent $5$, with $L^{20}$ copies of the normalized $\pi_\phi$. This law is nonzero by the lower bound on $\nu(F_y)$ and has stable support. Lemma~\ref{exact} gives a set $X'\subseteq X$ agreeing on the tests with
\[
 c(X')>T/L^{H+25A}>4m'.
\]
Take $y_0\in X'$ outside the exceptional set, then discard from $X'$ the points differing from $y_0$ by more than $2L^{-4}\le L^{-2}$ in the normalized law. This costs at most $m'$ and the distance bound holds also in $\pi_\phi$. Form $\psi$ by suppressing outputs on $D'=\{z:\phi(z)\in I_{y_0}\}$, of measure at most $M/L$. Then $\pi_\psi(I_y)=\pi_\phi(I_y\setminus I_{y_0})\le L^{-2}$, and the new event is $F_y\setminus D^\prime$. Discard points with $\nu(F_y\cap D')\ge bL^{-\beta}/2$. By \eqref{ext} with subevents in $D'$ at threshold $b'=bL^{-\beta}/2\ge\delta_0$, they cost at most $T((2L^\beta)^4/L)^D\le TL^{-D/4}$. This leaves cost greater than $T/L^{2H}$ and event measures greater than $bL^{-\beta}/2>bL^{-2\beta}$. Thus $L^2$ works, a contradiction.

\end{proof}

\smallskip\noindent\textit{Testing a system.}

\begin{lemma}\label{force224}
For a fixed system and a board $X\subseteq Y$ disjoint from its supports, there is a list of at most $R^V$ points in those supports and an exceptional subset of $X$ of cost at most $m_R R^V$ with the following property. For each nonexceptional $y$ seeing all listed points there is a subset of $B_y$ of measure at most $b R^{-10C_0}$ whose removal guarantees, at every remaining outcome in $B_y$,
\[
              \alpha_z(V(G)\setminus N(y))\le R^{-2C_0}.
\]
\end{lemma}

\begin{proof}

Let $U$ be the support and $\pi=\mathbb E_\phi\pi_\phi$ for the system map. Apply Lemma~\ref{sample}(1) with $m=m_R$ and exponent $3000C_0$. In the fractional setting use the mean output laws of the $N$ parts under $\nu_0$, each normalized to a probability by \eqref{presence}. In the ordinary setting use $N$ copies of the normalized $\pi$. In either case the tests form a stable set. Normalizing only increases masses, so outside an exception of cost at most $m_R$ any point seeing the tests has $\pi(I_y)\le2R^4/N\le\epsilon^2$, where $\epsilon=R^{-1024C_0}$.

Put $\delta=R^{-20C_0}$ and let $F_\phi$ be the exceptional set of Lemma~\ref{test}. Exclude also points in $F_\phi$ with probability at least $\delta$. This costs at most $m_R/\delta$, by averaging fractional colorings and scaling in the fractional case, and directly in the deterministic case. These losses and the tests fit the bounds by the choice of $V$. For a remaining $y$ seeing all tests, Lemma~\ref{test} and $\nu(B_y)\le2b$ give
\[
 b^{-1}\int_{B_y}\alpha_z(I_y)\,d\nu
 =b^{-1}\mathbb E_\phi\nu\{z\in B_y:\phi(z)\in I_y\}
 \le\delta+2\Pr(y\in F_\phi)+2\pi(I_y)/\epsilon\le5\delta.
\]
The outcomes in $B_y$ with $\alpha_z(I_y)>R^{-2C_0}$ have measure at most $5bR^{-18C_0}\le bR^{-10C_0}$.
\end{proof}

\section{Extending a list by a common nonneighbor}\label{sec:transport}
This section is only for part 3. Continue in the fractional setting with the rank bounds of Section~\ref{sec:map}. We use a set $X\subseteq Y$ for the new systems, a disjoint set $O\subseteq Y$ of at most $n_*$ earlier vertices, and a subprobability measure $\beta_z$ on $O$ for each outcome $z$ in $\Omega_0$. Only vertices active at $z$ have positive mass. For $y\in X$ take allowed events $E_y\subseteq B_y\cap\Omega_0$ of $\nu$-measure at least $b/3$ such that
\begin{equation}\label{external224}
           \beta_z(O\setminus N(y))\le R^{-2C_0}\qquad(z\in E_y).
\end{equation}
For a system on $X$ using these events a partial coupling on nonedges is a family of nonnegative matrices $\xi_z(x,y)$ on $O\times X$, zero on adjacent pairs, whose row and column sums are bounded by $\beta_z(x)$ and $\alpha_z(y)$ respectively. Its mass is $\int\sum_{x,y}\xi_z(x,y)\,d\nu_0(z)$. Such couplings need no specified minimum mass at individual outcomes.

\begin{lemma}\label{small224}
Suppose $\cost(X)>m_R R^F$. Then there are $X'\subseteq X$ of cost greater than $m_R P_R$ and further events $E'_y\subseteq E_y$ of measure at least $b/4$ on $X'$ such that every system on $X'$ using the further events admits only partial couplings on nonedges of mass at most $R^{-5}$.
\end{lemma}
\begin{proof}
Suppose the assertion fails. On the support of $d\mu(z,x)=d\nu_0(z)\beta_z(x)$ use the $L^2(\mu)$ inner product. The total mass is at most one. Given a board $D\subseteq X$ and deletions $\mathcal D=(D_y\subseteq E_y:y\in X)$, consider all systems on $D$ using $E_y\setminus D_y$ and all their partial couplings. Write $p(z,x)=\sum_y\xi_z(x,y)/\beta_z(x)$ for the resulting densities. Every $0\le p'\le p$ is also obtainable, by scaling individual rows. Extend densities by zero off the support of $\mu$.

\smallskip\noindent\textit{A least-squares bound.}
For $\epsilon=R^{-6}$ put
\[
 g(D,\mathcal D)=\min_a\{\|a\|_2^2:\ \langle 1-a,p\rangle\le\epsilon
                   \text{ for every such }p\}.
\]
Minimize over all real functions. The feasible set is closed, convex and contains $1$. The minimizer satisfies $0\le a\le1$, since clipping preserves feasibility by testing with $p\mathbf1_{\{a\le1\}}$. Minimization along a segment to any feasible $b'$ gives
\begin{equation}\label{ls}
       \langle a,b'\rangle\ge\|a\|_2^2,\qquad
       \|b'-a\|_2^2\le\|b'\|_2^2-\|a\|_2^2 .
\end{equation}
Moreover for any $w\ge0$ with $s=\langle a,w\rangle>0$, some actual system and coupling satisfy
\begin{equation}\label{real}
                       \langle p,w\rangle>\epsilon s .
\end{equation}
Indeed $b'=1-w/s$ violates \eqref{ls} since $\int a\,d\mu\le1$, so it violates a constraint.

Write $\|\mathcal D\|=\max_{y\in X}12\nu(D_y)/b$. For $\|\mathcal D\|\le1$ and $c(D)>m_RP_R$, failure gives a density of integral greater than $R^{-5}$. Thus $\|a\|_2\ge\langle a,p\rangle>R^{-5}-\epsilon$ and $g>R^{-11}$. Set
\[
 f(D)=\max\{1,\,2R^{11}\min_{\|\mathcal D\|\le1}
                          R^{40\|\mathcal D\|}g(D,\mathcal D)\}.
\]
This is monotone since enlarging the board adds constraints, and $f\le2R^{11}$ using no deletions. The minimum is attained by finiteness.

Apply Lemma~\ref{proj} to $X$ at budget $m'=m_R R^{3V}$ with $R,Q,P$ as in Section~\ref{sec:setup}. The choice of $F$ gives the cost hypothesis. Write $Y',J',r'$ for its reference board, contact graph and parameter, with $2\le r'\le R^2$. On $Y'$ fix minimizing deletions $\mathcal D^0$, value $g_0$ of $g$ and minimizer $a_0$. Since $g_0>R^{-11}$ and the penalized minimum is at most one, $\|\mathcal D^0\|<1/2$. Every response $D=H_i(S)\setminus Z$ with legal requests $|S|\le Q$ and $c(Z)\le m'$ has $c(D)>m'>m_RP_R$ and $f(D)>f(Y')/r'$. The floor in $f$ is inactive on both boards. For any enlargement $\mathcal D$ of $\mathcal D^0$ of size at most $\|\mathcal D^0\|+R^{-1}$ this gives
\begin{equation}\label{remain}
         g(D,\mathcal D)>g_0 R^{-40/R}/r'\ge g_0/(4r').
\end{equation}

\smallskip\noindent\textit{Stabilization and sampling.}
At each index start with $S=Z=\varnothing$ and deletions $\mathcal D^0$. A batch adds at most $R^{2V}$ legal requests, removes vertices of additional cost at most $m_R R^{2V}$ and deletes additional events of measure at most $bR^{-9C_0}$ per vertex. As in Lemma~\ref{lift}, minimize $g+\Delta j$ over feasible sequences of $j$ batches, where $\Delta=R^{-4C_0}$. Comparison with $j=0$ gives $j\le R^{4C_0}$. Even with one more, the requests fit in $Q$, vertex loss in $m'$ and extra deletion size in $12(R^{4C_0}+1)R^{-9C_0}\le R^{-1}$. Write $a_i,g_i$ for the minimizer and value of $g$ after these batches. Restrictions drop constraints, so $a_0$ is feasible here and $a_i$ stays feasible after another batch. One more batch decreases $g$ by at most $\Delta$. By \eqref{ls} the new minimizer differs from $a_i$ in $L^2$ by at most $\sqrt\Delta$, and $\langle a_i,a_0\rangle\ge g_i$.

Sample $(z,x)$ from $d\lambda=a_0^2\,d\mu/g_0$. Given this sample, retain indices independently with probabilities $u_i=\min(1,a_i/a_0)$, taken as zero at zero denominators. Since $a_0^2u_i=\min(a_0^2,a_0a_i)\ge a_0a_i-a_i^2/4$, we get
$\mathbb E_\lambda u_i\ge 3g_i/(4g_0)>(r')^{-5}$ by \eqref{remain}. On the antichain described in Section~3 in $J'$ we have $\chi_f>(r')^{P-1}$ and $\omega<r'$. Apply $(A_h)$ with $W=(r')^5$ to obtain a fixed admissible list, numbered $1,\ldots,h$, with $\mathbb E_\lambda\prod_i u_i>(r')^{-5E}$. By $a_i\ge a_0^2u_i$ and Jensen (pad $\mu$ with zeros),
\[
 \int\prod_i a_i\,d\mu
 \ge \left(\int a_0^2\prod_i u_i\,d\mu\right)^h>R^{-h(11+10E)}.
\]

\smallskip\noindent\textit{One batch per position.}
Process the odd positions first. At each, make a double request towards each consecutive neighbor as in Section~3. At each even position apply Lemma~\ref{force224} to the already fixed systems of its consecutive neighbors against the current core. Request their tests, remove the exceptional vertices and delete the indicated events for the remaining points seeing the tests, intersecting deletions with $E_y$. These requests are legal by the double requests, and two neighbors fit in one batch.

At each step replace the current factor $a_i$ in the product integral by the new minimizer, losing at most $\sqrt\Delta$ by Cauchy--Schwarz. Then apply \eqref{real} with the product of all other factors as $w$, fixing an actual system and coupling with density $p_i$ in its place. All factors stay in $[0,1]$. At every step the integral stays positive, and at the end
\[
 \int\prod_i p_i\,d\mu
 >R^{-h(17+10E)}-h\sqrt\Delta>\tfrac12 R^{-h(17+10E)} .
\]
For consecutive positions the product of the two system laws $\alpha_{i,z}$ gives mass at most $R^{-2C_0}$ to nonedges at every $z$, by Lemma~\ref{force224} at the even position.

\smallskip\noindent\textit{Three independent copies given one outcome.}
Draw $z\sim\nu_0$. At $z$ form a joint subprobability $\sigma_z$ by drawing $x$ at position zero from $\beta_z$, then all $h$ leaves independently given $x$, with laws $\xi_{i,z}(x,\cdot)/\beta_z(x)$. Retain only complete draws. Every leaf misses $x$. The marginals are dominated by $\beta_z$ at zero and $\alpha_{i,z}$ at $i$, the latter by summing over $x$ and using the column bounds. Since $\|\sigma_z\|=\sum_x\beta_z(x)\prod_i p_i(z,x)$, the total mass of $\sigma_z^{\otimes3}$ averaged over $z$ is
\[
 \mathbb E_{\nu_0}\|\sigma_z\|^3\ge\left(\int\prod_i p_i\,d\mu\right)^3>R^{-C_0}.
\]
Take zero and odd positions $i\ge3$ from copy one, positive even positions from copy two, and position one from copy three. All points are active, and disjointness makes them distinct. All required nonedges follow from copy one or from anticompleteness of nonconsecutive opposite-parity containers. Consecutive positions use different copies, so failed edges cost at most $hR^{-2C_0}$ by the marginal bounds, using \eqref{external224} for $0,1$.

Yet the fixed supports including $O$ have union of size at most $n_*+hNRn\le2W^K$. By Section~\ref{sec:setup} the $\nu_0$-probability of any active admissible list of length $h+1$ there is at most $(2W^K)^{h+1}W^{-e_0}/b<R^{-C_0}/2$. This contradicts the surviving mass.

\end{proof}

\section{The last rank descent}
In both settings let $r=\lfloor\sqrt R\rfloor$ and $k=r+1$. We prevent $k$ consecutive clique choices from the start at budget $m_r$. Each chosen vertex, called a head, belongs to the first position of a replacement of $P_{t-1}$. In each of the remaining $d$ positions, called coordinates, record a system supported there. This is one row, fixed before the next move.

Before a move exclude all previous heads and all previous supports. For each earlier system apply Lemma~\ref{force224} to the remainder. Remove all the exceptional sets from the remainder and collect all test lists. There are at most $dkR^V\le R^{2V}$ tests. A vertex of the remainder is eligible if it is in the first position of a replacement of $P_{t-1}$ in that remainder having cost greater than $m_R R^F$ in every position and identical answers on all the tests throughout the replacement. By applying Lemma~\ref{exact} to the ineligible set, its cost is at most $m_R R^{F+(2V+2)A}$. Forbid it as well. The budget is respected, since
\[
 k+dk(NRn+m_RR^V)+m_R R^{F+(2V+2)A}
             \le m_R R^{H/2}\le m_r .
\]
Here $kNRn\le n_*\le W^K$ and $m_R>W^{D-H}$. After a legal choice take a witnessing replacement.

For each earlier adjacent head the new head sees an entire support in some coordinate of that earlier row. Otherwise prepend the new head to the earlier one followed by one missed point per support in order, giving an induced $P_t$. Assign one such coordinate to the pair. For a coordinate $j$ of the new row let $X$ be the corresponding position. Let $\mathcal I$ consist of the earlier adjacent rows whose pair with the new row was assigned $j$. Write $\alpha_{i,z}$ for the system law of row $i$ at coordinate $j$, and take
\[
                \beta_z=k^{-1}\sum_{i\in\mathcal I}\alpha_{i,z}
\]
on the union $O$ of those supports. This includes the zero measure if $\mathcal I$ is empty. We have $|O|\le kNRn\le n_*$. Every point $y$ of $X$ sees all tests for these systems by agreement with the head. From $B_y\cap\Omega_0$ delete the exceptional events of Lemma~\ref{force224} for these systems. This costs at most $kbR^{-10C_0}$ in measure, leaving $E_y$ of measure at least $b/3$, with $\beta_z(O\setminus N(y))\le R^{-2C_0}$ on $E_y$.

In the fractional setting use \eqref{external224} and Lemma~\ref{small224}, then Lemma~\ref{parts} on the returned board and events. In the ordinary setting use Lemma~\ref{parts} directly. Record the resulting system. For every $i\in\mathcal I$ any partial coupling on nonedges between its law and the new one has mass at most $kR^{-5}$. In the fractional case divide the coupling by $k$ to apply Lemma~\ref{small224}. In the ordinary case the two domains are disjoint, since simultaneous outputs would be active and nonadjacent, contributing at least $1/k$ to the missed mass on $E_y$ for the new output $y$.

\smallskip\noindent\textit{Independent coordinates.}
Suppose the heads form a clique. Fix one coordinate and let $J$ be the graph on the $k$ rows whose edges are the pairs assigned this coordinate. In both settings the row laws satisfy \eqref{presence}, since in the ordinary setting $v\le M$ by stability of the active sets and thus $q\le1$.

For each edge of $J$ in turn, at every outcome greedily couple the remaining laws on nonedges, subtracting the used marginals from both rows. Stop when no nonedge remains between the two positive supports. This takes finitely many steps by exhausting one endpoint at a time. The surviving laws $\theta_{i,z}$ have completely adjacent supports across each edge at each $z$. Each edge used a partial coupling of the original laws, so for every row
\[
         \mathbb E_{\nu_0}\|\theta_{i,z}\|
                \ge R^{-\gamma}-(k-1)kR^{-5}\ge R^{-\gamma}/2 .
\]

For any probability vector $\lambda$ on the rows put $\theta_z=\sum_i\lambda_i\theta_{i,z}$. This is a random map law on at most $kNRn\le n_*$ vertices. Choose the whole row with law $\lambda$, draw its map, and at every $z$ retain output $x$ with probability $\theta_{i,z}(x)/\alpha_{i,z}(x)$ when the denominator is positive. Do this before querying the outcome. Suppression preserves stable images. With a single block in the score, $\mathbb E_{\nu_0}L(\theta_z)\le v/M$. Cauchy--Schwarz yields
\[
 \mathbb E_{\nu_0} w(\theta_z)\ge
     (M/v)(\mathbb E_{\nu_0}\|\theta_z\|)^2\ge (M/4v)R^{-2\gamma}.
\]
For a stable set $S_z$ attaining $w(\theta_z)$ the rows $\{i:\theta_{i,z}(S_z)>0\}$ form a stable set of $J$. Their $\lambda$-mass is at least $q w(\theta_z)$ since each row contributes at most $1/q$ before weighting. Thus every $\lambda$ gives some stable set of $J$ mass at least $\delta=R^{-3\gamma}/4$. Apply this to the law in \eqref{dual222} on $J$ to get $\chi_f(J)\le1/\delta$.

Independently in the $d$ coordinates sample a stable set of rows with each marginal at least $\delta$. Their intersection has expected size at least $k\delta^d>R^{7/20}/4^d>1$, but every pair is an edge in some coordinate. This contradiction proves the rank descent of Section~\ref{sec:map}.

\begin{proof}[Conclusion of Proposition~\ref{all}]
We obtained $c(G)\le W^{(p+9)D}$ in both settings. This proves part 2 with $D'=(p+9)D$ and part 3 with exponent $\max(e_0,(p+9)D)$ in $(A_{h+1})$.
\end{proof}

\section*{Use of generative AI} 

    The proof presented in this paper was developed through a series of discussions with ChatGPT-6.3 (OpenAI).
    The entire proof has been formally verified in Lean~4.
    The authors take full responsibility for the content of the paper.

\end{document}